\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[skip=0.75\baselineskip,indent=0pt]{parskip}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{0,56,164}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,bookmarksnumbered=true]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\W}{\mathcal W}
\newcommand{\paperauthor}{}
\title{Improved Lower Bounds for Self-Avoiding Walks}
\author{Samuel Korsky}
\date{December 12, 2026}
\hypersetup{pdftitle={Improved Lower Bounds for Self-Avoiding Walks},pdfauthor={\paperauthor}}

\begin{document}
{\setlength{\parskip}{0pt}\maketitle}

\smallskip

\begin{abstract}
\noindent For a uniformly chosen $n$-step self-avoiding walk on the square lattice, we prove that the mean distance between its ends is at least $n^{1/2-\varepsilon}$ for every $\varepsilon>0$ and all sufficiently large $n$.
\end{abstract}

\section{Introduction}

An $n$-step self-avoiding walk on the square lattice must at some time be at least $c\sqrt n$ away from its starting point, simply because it visits $n+1$ distinct vertices. At the last step it may be only one unit away. For instance, delete one edge from a cycle through a $2k\times2k$ array of lattice vertices. How far from its starting point does the walk end on average?

Let $\W_n$ be the set of all $n$-step self-avoiding walks from the origin. Each is a sequence $\omega=(\omega_0,\ldots,\omega_n)$ of distinct vertices of $\Z^2$ with $\omega_0=0$ and consecutive vertices nearest neighbours. Give $\W_n$ the uniform law $\Prob_n$ and write $d_2(n)=\E_n[\lVert\omega_n\rVert_2]$ for the mean Euclidean distance between the ends.

\begin{theorem}\label{thm:main}
For every $\varepsilon>0$ and all sufficiently large $n$, \[d_2(n)\ge n^{1/2-\varepsilon}.\]
\end{theorem}

The question arose in the study of polymers. Orr~\cite{orr} and Flory~\cite{flory} studied how the size of a long chain is affected by the fact that two segments cannot occupy the same space. For a simple random walk the root-mean-square distance is $\sqrt n$. How much further does the walk spread when repeated visits are forbidden?

Writing in 1961, Erd\H{o}s~\cite[p.~254]{erdos} recalled first hearing the problem in 1949. He recorded two conjectures for the square lattice, $d_2(n)/\sqrt n\to\infty$ and $d_2(n)/n\to0$. Duminil-Copin and Hammond~\cite{subballistic} proved the second by showing that for each $v>0$ the probability of reaching distance $vn$ during the walk decays exponentially in $n$. The first remains open.

Theorem~\ref{thm:main} gives $\liminf_{n\to\infty}\log d_2(n)/\log n\ge1/2$. It leaves open whether $d_2(n)\ge c\sqrt n$ for some fixed $c>0$. The predicted exponent is $3/4$, from the calculation of Nienhuis~\cite{nienhuis}. Jensen's enumeration of square-lattice walks~\cite{jensen} gives strong numerical support for this prediction.

Madras~\cite[Proposition~1.1]{madras} proved lower bounds of order $n^{1/4}$ for the mean distance and $n^{1/3}$ for the root-mean-square distance. For the mean distance itself, Korsky~\cite[Theorems~1.1 and~1.2]{korsky} obtained a lower bound of order $n^{1/3}$ at every length and of order $n^{2/5}$ at infinitely many lengths.

Madras unfolded a walk that goes far to the right and ends near the origin. Reflecting the final portion at the first visit to the rightmost column gives a walk that ends far to the right. How many walks can give the same image? Each possible line of reflection gives at most one. Madras suggested improving his bound by counting these lines~\cite[p.~118]{madras}. For a fold that deletes an edge, Korsky~\cite[Lemma~2.1]{korsky} used the order of crossings in the plane to bound the mean number of such lines in an interval of length $m\ge1$ by $C\sqrt m$.

We fold at vertices, keeping the length fixed. For every $\eta>0$ and all large $n$, at most a fraction $n^{-2}$ of walks admit more than $n^\eta$ folds of the kind we need. The idea is to pair the folds. The first turns the walk back to the left and the second turns it to the right again. For suitable pairs the walk remains self-avoiding and a single vertical line from a coarse grid locates both turns. We will have many more choices of pairs than grid lines, and can make this saving in several disjoint strips.

\section{Unfolding a walk}

Write $x_t$ for the first coordinate of $\omega_t$ and $D=x_n$. Suppose $D>0$. Call an integer $0<a<D$ a \emph{cut} if, after the first visit to the line $x=a$, the walk never goes to its left. Thus, with $\tau_a$ the time of that first visit, \[x_t<a\quad(t<\tau_a),\qquad x_{\tau_a}=a,\qquad x_t\ge a\quad(t\ge\tau_a).\] To \emph{fold} at $a$, reflect the part of the walk from time $\tau_a$ onwards in $x=a$. This fixes $\omega_{\tau_a}$.

A cut $a$ is \emph{good} if $2D/5\le a\le3D/5$ and folding at $a$ gives a self-avoiding walk. Let $F(\omega)$ count the good cuts, with $F(\omega)=0$ when $D\le0$. The restriction to the middle fifth of the interval $[0,D]$ will be useful in Section~\ref{sec:pair}.

\begin{lemma}\label{lem:count}
For every $\eta>0$ and all sufficiently large $n$, \[\Prob_n(F>n^\eta)\le n^{-2}.\]
\end{lemma}

Sections~\ref{sec:pair}--\ref{sec:many} prove the lemma. We first deduce the theorem.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $u=\Prob_n(\lVert\omega_n\rVert_2\ge\sqrt n/12)$. Take any walk outside this event and put $H=\max_t\lVert\omega_t\rVert_\infty$. The square $[-H,H]^2$ contains all $n+1$ vertices, so $(2H+1)^2\ge n+1$ and $H\ge\sqrt n/3$ for large $n$.

Rotate the walk by a multiple of $90^\circ$ so that its largest first coordinate is $H$, breaking ties by a fixed rule. At the first visit to $x=H$, reflect the rest of the walk in this line. All earlier vertices lie strictly to the left of the line and the reflected portion lies on or to its right. This gives a self-avoiding walk of the same length.

If $v$ was the first coordinate of the endpoint after rotation, the new endpoint has first coordinate $D=2H-v$. Since $|v|\le\sqrt n/12\le H/4$, we have $7H/4\le D\le9H/4$. In particular the new walk belongs to the event counted by $u$, and $2D/5\le H\le3D/5$. Folding at $H$ recovers the rotated walk, so $H$ is a good cut of the new walk.

The cut and the rotation determine the original walk. Thus a walk $\omega$ has at most $4F(\omega)$ preimages. Using Lemma~\ref{lem:count} with $\eta=\varepsilon/2$ and the bound $F\le n$ on the exceptional set gives \[1-u\le4n^\eta u+4n\cdot n^{-2}.\] For large $n$ we get $u\ge n^{-\eta}/10$ and hence $d_2(n)\ge u\sqrt n/12\ge n^{1/2-\varepsilon}$.
\end{proof}

\section{Folding at two cuts}\label{sec:pair}

The step into a good cut is east. The next step must be vertical. A west step would violate the cut condition and an east step would fold onto the preceding vertex. Call the cut positive if this vertical step is north and negative if it is south.

Take two good cuts $a<b$. Write $i=\tau_a$, $j=\tau_b$, $d=b-a$ and $L=a-d$. Reflect the portion between times $i$ and $j$ in $x=a$. The vertex at time $j$ moves from $x=b$ to $x=L$. Translate the rest of the walk left by $2d$ to meet it. We call this a \emph{double fold}. Figure~\ref{fig:pair} shows the part of the walk near the cuts.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.317cm,y=.302cm,line cap=round,line join=round]
\begin{scope}
\foreach \x/\lab in {2/p,10/a,16/b,20/c,26/q} {
\draw[gray!65,dashed,thin] (\x,-1)--(\x,11);
\node[below] at (\x,-1) {\small $\lab$};
}
\draw[line width=1.25pt] (0,0)--(2,0)--(2,1)--(6,1)--(6,2)--(10,2);
\draw[line width=1.4pt,linkblue] (10,2)--(10,4)--(13,4)--(13,5)--(16,5);
\draw[line width=1.25pt] (16,5)--(16,7)--(17,7)--(17,8)--(20,8)--(20,9)--(26,9)--(26,10)--(28,10);
\fill (10,2) circle(1.8pt);
\fill (16,5) circle(1.8pt);
\node at (14,12.2) {\small Before folding};
\end{scope}
\begin{scope}[xshift=10.63cm]
\foreach \x/\lab in {2/p,4/L,10/a,14/{q-2d}} {
\draw[gray!65,dashed,thin] (\x,-1)--(\x,11);
\node[below] at (\x,-1) {\small $\lab$};
}
\draw[line width=1.25pt] (0,0)--(2,0)--(2,1)--(6,1)--(6,2)--(10,2);
\draw[line width=1.4pt,linkblue] (10,2)--(10,4)--(7,4)--(7,5)--(4,5);
\draw[line width=1.25pt] (4,5)--(4,7)--(5,7)--(5,8)--(8,8)--(8,9)--(14,9)--(14,10)--(16,10);
\fill (10,2) circle(1.8pt) node[right] {\small $A$};
\fill (4,5) circle(1.8pt) node[left] {\small $B$};
\node at (8,12.2) {\small After folding};
\end{scope}
\end{tikzpicture}
\caption{The blue portion is reflected and the tail moves left by $2d$. The walk enters $A$ going east and $B$ going west, and leaves both going north. Section~\ref{sec:recover} uses the cut $c$.}\label{fig:pair}
\end{figure}

\begin{lemma}\label{lem:pair}
Let $p<a<b<q$ be good cuts. Suppose $a,b$ have the same sign and \begin{equation}\label{eq:room}d=b-a<\min\{a-p,q-b\}.\end{equation} Then the double fold at $a,b$ gives a self-avoiding walk.
\end{lemma}

\begin{proof}
Write $\rho_s$ for reflection in $x=s$. Denote the three portions of the new walk by \[U=\omega[0,i],\qquad V=\rho_a\omega[i,j],\qquad T=\omega[j,n]-(2d,0),\] where $\omega[s,t]$ includes both endpoints. Let $A$ and $B$ be the two joins, in order.

Consider the two walks \begin{equation}\label{eq:single}U\,V\,(\rho_L T)\qquad\text{and}\qquad(\rho_a U)\,V\,T.\end{equation} The first is the single fold at $a$. The second is the single fold at $b$ followed by reflection of the whole walk in $x=a$, since $\rho_a\rho_b$ is translation to the left by $2d$. Both are self-avoiding. Thus the only possible intersection in $UVT$ is between $U$ and $T$.

Suppose they meet. Let $C$ be the last vertex along $U$ that also lies on $T$. Follow $U$ from $C$ to $A$, then $V$ to $B$, then $T$ from $B$ to $C$. This gives a simple polygon. Indeed, the choice of $C$ excludes another meeting of the first and last arcs, and~\eqref{eq:single} excludes all other intersections, including $C=A$ or $C=B$. Edges of the square lattice can only cross at a vertex.

The polygon lies in the strip $p\le x<q-2d$. To see this, note that $U$ stays in $x\le a$, $V$ in $L\le x\le a$, and $T$ in $x\ge L$. Condition~\eqref{eq:room} gives $p<L<a<q-2d$. Thus $C$ occurs after time $\tau_p$ on $U$ and before time $\tau_q$ on the translated portion $T$. The cut conditions at $p,q$ keep these two arcs inside the strip.

We now trace two paths from the polygon to the outside of this strip. From $A$ follow $\rho_a U$ backwards. After leaving $A$ this path lies strictly to the right of $x=a$, so it misses $U$ and $V$. It misses $T$ by the second walk in~\eqref{eq:single}.

From $B$ go a quarter of a unit west, then follow $\rho_L T$ translated a quarter of a unit west. The small shift keeps this path strictly to the left of $x=L$ after it leaves $B$, so it misses $V$ and $T$. It also misses $U$. Indeed, $U$ and $\rho_L T$ are disjoint by the first walk in~\eqref{eq:single}, and disjoint square-lattice paths have distance at least one.

Here we use the restriction to the middle fifth. The first path ends at horizontal coordinate $2a\ge4D/5>q-2d$. The second ends at $2L-(D-2d)-1/4=2a-D-1/4<p$. Both endpoints are outside the strip.

If the two cuts are positive, the oriented polygon turns from east to north at $A$ and from west to north at $B$. The first path leaves to the east, on the right of the polygon, and the second leaves to the west, on its left. For negative cuts the two sides are reversed. The interior of a simple polygon lies consistently on one side as we go around it. Thus one of the paths enters the interior. By the Jordan curve theorem it must meet the polygon again to get outside the strip. This is a contradiction.
\end{proof}

\section{Recovering both cuts from one line}\label{sec:recover}

Consider several pairs as in Lemma~\ref{lem:pair} with disjoint intervals $[p,q]$. For one double fold, the walk stays to the left of $p$ before $\tau_p$, in $[p,q-2d)$ for $\tau_p\le t<\tau_q$, and at or to the right of $q-2d$ thereafter. This follows from the cuts at $p,q$ and the inequalities $p<L<a<q-2d$.

Each fold shortens its strip by $2d$ and shifts later strips left by $2d$. They remain disjoint and in order, so all folds can be made together without creating intersections or changing any times.

Consider one of the pairs. Write $w_t$ for the first coordinate at time $t$ in the resulting walk and put $R=w_i$ and $S=w_j$, where $i=\tau_a$ and $j=\tau_b$. These are the new coordinates of $A$ and $B$. Earlier folds shift them equally, so $R-S=d$.

\begin{lemma}\label{lem:line}
Suppose there is a cut $c$ with $b<c<q$ and $g=c-b\le d$. Given the resulting walk and any one number $z$ with \begin{equation}\label{eq:z}S<z\le S+g,\end{equation} we can recover both $i$ and $j$.
\end{lemma}

\begin{proof}
Let $t_*$ be the last time at which $w_t<z$. Between times $j$ and $\tau_c$ the walk has only been translated, so $w_{\tau_c}=S+g$. From $\tau_c$ onwards the walk stays at or above $S+g$, by the cut at $c$ and the separation of the strips. Since $w_j=S<z$, we have $j\le t_*<\tau_c$.

Up to time $t_*$ the first visit to the largest horizontal coordinate occurs at $i$. Indeed, the walk first reaches $R$ at $i$, the reflected portion stays between $S$ and $R$, and from $j$ until just before $\tau_c$ the walk stays below $S+g\le R$. This determines $i$.

From time $i$ onwards the first visit to the smallest horizontal coordinate occurs at $j$. The reflected portion first reaches $S$ at its end, by the cut at $b$, and the rest of the walk stays at or above $S$. This determines $j$, as illustrated in Figure~\ref{fig:line}.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.353cm,y=.245cm,line cap=round,line join=round]
\draw[->] (-.1,-1)--(39.7,-1) node[right] {\small time};
\draw[->] (0,-1.15)--(0,17.4) node[above] {\small $w_t$};
\foreach \h/\s/\lab in {10/12/R,8/28/{S+g},4/21/S} {
\draw[gray!68,dashed,thin] (0,\h)--(\s,\h);
\node[left] at (0,\h) {\small $\lab$};
}
\draw[linkblue,dashed] (0,6)--(38,6);
\node[left,linkblue] at (0,6) {\small $z$};
\foreach \t/\h/\lab in {12/10/i,21/4/j,25/5/{t_*},28/8/{\tau_c}} {
\draw[gray!70,dotted] (\t,-1)--(\t,\h);
\node[below] at (\t,-1) {\small $\lab$};
}
\draw[line width=1.2pt] (0,0)--(2,2)--(3,2)--(7,6)--(8,6)--(12,10);
\draw[linkblue,line width=1.4pt] (12,10)--(14,10)--(17,7)--(18,7)--(21,4);
\draw[line width=1.2pt] (21,4)--(23,4)--(24,5)--(25,5)--(28,8)--(29,8)--(35,14)--(36,14)--(38,16);
\foreach \t/\h in {12/10,21/4,25/5,28/8} \fill (\t,\h) circle (1.8pt);
\node[above] at (12,10.4) {\small first maximum up to $t_*$};
\node at (24,14.4) {\small last visit below $z$};
\draw[->,thin] (24,13.2)--(24.92,5.7);
\end{tikzpicture}
\caption{The horizontal coordinate of the walk on the right in Figure~\ref{fig:pair}. The line $x=z$ gives $t_*$. The first maximum up to $t_*$ gives $i$, and the first minimum from $i$ onwards gives $j$.}\label{fig:line}
\end{figure}

For example, measure time and horizontal position in Figure~\ref{fig:line} from the first vertex shown. With $z=6$, the last time below the line is $25$. Up to that time the largest value is $10$, first reached at time $12$. From time $12$ onwards the smallest value is $4$, first reached at time $21$. Thus $i=12$ and $j=21$. The same two times are recovered from any of the four levels $5,6,7,8$.

The line $x=z$ need not pass through either marked vertex. Any line in~\eqref{eq:z} works, so we can use a single grid for many different choices of $b$.

Given one such line for each pair, recover all the times by Lemma~\ref{lem:line}. Undo the folds from right to left. At each pair reflect the portion from $i$ to $j$ in $x=R$ and translate the portion from $j$ onwards to the right by $2(R-S)$. These operations recover the original walk. Reading its horizontal coordinates at the recovered times gives the original pairs of cuts as well.

\section{Counting walks with many good cuts}\label{sec:many}

Fix an integer $r\ge5$ and put $m=\lceil(n+1)^{1/r}\rceil$. We will show that \begin{equation}\label{eq:tail}\Prob_n(F>2m^4)\le n^{-2}\end{equation} for all sufficiently large $n$, depending on $r$. The idea is to find $3r$ disjoint strips, each offering at least $m^2$ choices of a double fold. For each strip we need only record one of $m$ grid lines to undo the fold.

\subsection{Choosing a grid}

On a walk with $F>2m^4$, mark all the good cuts of a sign that occurs more than $m^4$ times. Divide $[0,m^r)$ into $m$ equal half-open intervals. Repeat in each interval down to unit intervals, for $r$ rounds in all. Call an interval \emph{rich} if it contains at least $m^2$ marks.

Put $k=1+\lfloor\log_2 n\rfloor$. Some interval $J$ has at least $k^3$ rich children. Otherwise at depth $\ell$ there are at most $k^{3\ell}$ rich intervals, since the parent of a rich interval is rich. Each has fewer than $m^3$ marks in its children that are not rich. This counts every mark once, when its interval first ceases to be rich. The initial interval is rich and no unit interval is rich. Thus the total number of marks is at most \[m^3\sum_{\ell=0}^{r-1}k^{3\ell}<m^4\] for large $n$, since $r$ is fixed. This is a contradiction.

Write $h$ for the length of a child of $J$. Our grid consists of the $m$ right endpoints of the children of $J$. Every interval $(S,S+g]$ lying in $J$ with $g\ge h$ contains a grid point.

\subsection{Choosing the pairs}

Keep every other rich child of $J$ in order from left to right, so marks in different retained children are at least $h$ apart. Split the retained children into $3r$ consecutive groups of sizes differing by at most one. Take the leftmost mark in each child as its representative.

Work in one group. Let $p$ and $q$ be its first and last representatives. We seek representatives $a,b_0,c$ strictly between them, in that order, such that \begin{equation}\label{eq:pick}c-b_0<b_0-a,\qquad c-a<\min\{a-p,q-c\}.\end{equation} The first inequality will let us recover the fold and the second leaves room for it inside $[p,q]$.

Every distance between two representatives lies in one of the $k$ intervals $[2^s,2^{s+1})$, $0\le s<k$. Group the interior representatives by their nearer endpoint, $p$ or $q$, and the interval containing their distance to it. Break ties to the left. There are at most $2k$ classes. Our group has at least $k^3/(6r)-1$ representatives, so for large $n$ some class contains at least $k+2$ of them.

In this class the distances to the same endpoint lie in $[2^s,2^{s+1})$, so any two members are less than $2^s$ apart. Each is at least $2^s$ from both endpoints. Take the leftmost member as $a$. The second inequality in~\eqref{eq:pick} holds for any other member $c$.

At least $k+1$ members remain. Two of them, say $b_0<c$, have distances from $a$ in the same interval $[2^t,2^{t+1})$. Then $c-b_0<2^t\le b_0-a$, as required.

Since $b_0$ is the leftmost mark in its child, \emph{every} mark $b$ in that child satisfies $b_0\le b<c$ and \[h\le c-b\le c-b_0<b_0-a\le b-a<\min\{a-p,q-b\}.\] Thus Lemmas~\ref{lem:pair} and~\ref{lem:line} apply with $g=c-b\ge h$. Since the child of $b_0$ is rich, there are at least $m^2$ choices for $b$.

\subsection{Counting the choices}

\begin{proof}[Proof of Lemma~\ref{lem:count}]
Fix all auxiliary choices by a rule, leaving only the choice of $b$ in each group. The intervals $[p,q]$ are disjoint, so each walk with $F>2m^4$ gives at least $(m^2)^{3r}$ lists of pairs to fold together.

Record the resulting walk, $J$ and one grid point in $(S,S+g]$ per pair, in order from left to right. Each such interval lies in its shortened strip. The strips remain ordered, the first left edge stays fixed and the last right edge moves left. Hence all these intervals are still in $J$ and each contains a grid point. Section~\ref{sec:recover} recovers the walk and the list of pairs from this record.

There are $|\W_n|$ possibilities for the resulting walk, at most $1+m+\cdots+m^{r-1}\le m^r$ possibilities for $J$, and at most $m^{3r}$ lists of grid points. Counting the records gives \[|\W_n|\Prob_n(F>2m^4)\,(m^2)^{3r}\le|\W_n|\,m^r m^{3r}.\] Hence $\Prob_n(F>2m^4)\le m^{-2r}\le n^{-2}$, proving~\eqref{eq:tail}. Given $\eta>0$, choose $r$ so that $4/r<\eta$. Then $2m^4\le n^\eta$ for all sufficiently large $n$, as desired.
\end{proof}


\begin{thebibliography}{99}
\small
\setlength{\itemsep}{0.28\baselineskip}
\setlength{\parskip}{0pt}
\setlength{\parsep}{0pt}

\bibitem{orr} W. J. C. Orr, \href{https://doi.org/10.1039/TF9474300012}{Statistical treatment of polymer solutions at infinite dilution}, \emph{Trans. Faraday Soc.} \textbf{43} (1947), 12--27.

\bibitem{flory} P. J. Flory, \href{https://doi.org/10.1063/1.1747243}{The configuration of real polymer chains}, \emph{J. Chem. Phys.} \textbf{17} (1949), 303--310.

\bibitem{erdos} P. Erd\H{o}s, \href{https://users.renyi.hu/~p_erdos/1961-22.pdf}{Some unsolved problems}, \emph{Magyar Tud. Akad. Mat. Kutat\'o Int. K\"ozl.} \textbf{6} (1961), 221--254.

\bibitem{subballistic} H. Duminil-Copin and A. Hammond, \href{https://doi.org/10.1007/s00220-013-1811-1}{Self-avoiding walk is sub-ballistic}, \emph{Comm. Math. Phys.} \textbf{324} (2013), 401--423.

\bibitem{nienhuis} B. Nienhuis, \href{https://doi.org/10.1103/PhysRevLett.49.1062}{Exact critical point and critical exponents of $O(n)$ models in two dimensions}, \emph{Phys. Rev. Lett.} \textbf{49} (1982), 1062--1065.

\bibitem{jensen} I. Jensen, \href{https://doi.org/10.1088/0305-4470/37/21/002}{Enumeration of self-avoiding walks on the square lattice}, \emph{J. Phys. A} \textbf{37} (2004), 5503--5524.

\bibitem{madras} N. Madras, \href{https://doi.org/10.4153/CMB-2012-022-6}{A lower bound for the end-to-end distance of the self-avoiding walk}, \emph{Canad. Math. Bull.} \textbf{57} (2014), 113--118.

\bibitem{korsky} S. Korsky, \href{https://hexagonmath.org/2611.00979v1}{Lower bounds for self-avoiding walks}, Hexagon preprint 2611.00979v1 (2026).

\end{thebibliography}
\end{document}